\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=13pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{13394A}
\definecolor{teal}{HTML}{006660}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={Lifting modular circulations with individual edge bounds},
  pdfauthor={Daniel Cahill},pdfsubject={Graph theory and combinatorial optimization},
  pdfkeywords={modular flows, integral circulations, bonds, disjoint paths, computational complexity}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cut}[1]{\delta(#1)}
\newcommand{\score}{\sigma}
\newcommand{\heading}[1]{\par\medskip\noindent{\large\bfseries\color{ink}#1}\par\nobreak\smallskip}
\newcommand{\step}[1]{\par\noindent{\bfseries\color{ink}#1}\enspace\ignorespaces}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsf{doi:\,#1}}}
\title{Lifting modular circulations with individual edge bounds}
\author{Daniel Cahill}
\date{21 December 2026}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt}
\begin{center}
  {\LARGE\bfseries\color{ink}Lifting modular circulations\\[3pt]
   with individual edge bounds\par}
  \vspace{6pt}
  {\large Daniel Cahill}\quad\textcolor{teal}{\textbar}\quad 21 December 2026
\end{center}
\begin{quotation}\small
\noindent\textbf{Abstract.}
Given a finite loopless multigraph and an integer interval on each edge,
we characterize when every circulation modulo \(q\) lifts, with the same
residues, to an integer circulation in the intervals. The criterion uses
edge widths and one inequality for each orientation of each bond. It yields
the least uniform symmetric capacity in terms of the largest bond.
For every fixed \(q\ge2\), recognition is polynomial when all intervals
lie in \([1-q,q-1]\). Allowing the two intervals \([0,q-1]\) and
\([-q,q]\) already gives a coNP-complete problem on simple bipartite
graphs. For \(q\ge3\) the hard instances can also use only symmetric intervals.
\end{quotation}

\heading{1\quad The lifting problem}
Tutte's lifting theorem \cite{esperet,tutte} gives an integer representative
of every modular circulation with absolute values at most \(q-1\).
How far can these limits be changed, independently on each edge, while
preserving this guarantee for \emph{every} residue assignment?

Fix a reference direction on each edge of a finite loopless multigraph
\(G=(V,E)\). Let \(B\) be its incidence matrix, with \(+1\) at the tail
and \(-1\) at the head. Set \(h=q-1\) for an integer \(q\ge2\).
For integers \(L_e\le U_e\), call the intervals \emph{universal} if every
\(r\in(\Z/q\Z)^E\) with \(Br=0\) modulo \(q\) has a lift \(x\in\Z^E\) satisfying
\[
  Bx=0,\qquad x_e\equiv r_e\pmod q,\qquad L_e\le x_e\le U_e
  \quad(e\in E).
\]
Zero residues are allowed. The intervals need not contain zero.

Work within each connected component. A \emph{bond} is a nonempty cut
\(\cut S\) whose two shores induce connected subgraphs. Measure each crossing
edge outwards from \(S\). Its lower endpoint in this direction is
\(\ell_e(S)=L_e\) if its tail lies in \(S\), and \(-U_e\) otherwise.

\begin{theorem}[Universal lifting]\label{th:main}
The intervals are universal if and only if both tests hold.
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\topsep}{3pt}
\item Every nonbridge edge satisfies \(U_e-L_e\ge h\).
\item For every bond and each choice of its shore \(S\),
\begin{equation}\label{eq:score}
   \score(S):=\sum_{e\in\cut S}\bigl(\ell_e(S)+h\bigr)\ \le\ h .
\end{equation}
\end{enumerate}
Either kind of failure gives a modular circulation with no lift.
\end{theorem}

A bridge gives a singleton bond. Its two tests say precisely \(L_e\le0\le U_e\).
For a different obstruction, direct three parallel edges from \(s\) to \(t\)
and use \([-1,1]\) at \(q=3\). All widths pass, but \(\score(\{s\})=3>2\).
The residue vector \((1,1,1)\) balances modulo three and its only allowed
representative has net outflow three at \(s\).

Changing just the first interval to \([-2,1]\) reduces the score from \(s\)
to two. The opposite score is still three, and \((-1,-1,-1)\) now
witnesses failure. Changing the second interval to \([-1,2]\) as well
brings both scores to two. The three intervals
\([-2,1],[-1,2],[-1,1]\) are therefore universal, although none gives
the full symmetric range \([-2,2]\).

\newpage
\heading{2\quad Proof of Theorem~\ref{th:main}}
A nonbridge lies on a cycle, possibly a pair of parallel edges. A unit
circulation around that cycle and its multiples attain every residue on the
edge. A width below \(h\) misses a residue, giving the first obstruction.
Summing the conservation equations on one shore of a bridge forces value
zero, both integrally and modulo \(q\). Thus a bridge interval excluding zero
even rules out a lift of the zero circulation.

Assume henceforth that the widths pass and the bridge intervals contain
zero. For fixed \(r\), let \(a_e(S,r)\) be the least outward integer in the
interval with the prescribed outward residue. This minimum exists by the
width assumption on nonbridges and by the zero option on bridges.

\begin{lemma}[A fixed residue assignment]\label{lem:fixed}
A lift of \(r\) exists if and only if both orientations of every bond satisfy
\[
  \sum_{e\in\cut S} a_e(S,r)\le 0.
\]
\end{lemma}
\begin{proof}
Choose an integer representative \(p\) of \(r\). Write \(x=p+qy\).
The constraints become \(By=d=-Bp/q\) with integral bounds
\[
  l_e=\left\lceil (L_e-p_e)/q\right\rceil\le y_e\le
  u_e=\left\lfloor (U_e-p_e)/q\right\rfloor .
\]
Here \(d\) is integral and sums to zero on each component.
The bounded-flow cut criterion of Hoffman \cite{hassin} is
\[
 \sum_{e\in\delta^+(S)}l_e-\sum_{e\in\delta^-(S)}u_e
 \ \le\ \sum_{v\in S}d_v
\]
for every shore \(S\), where \(+\) denotes leaving and \(-\) entering.
Indeed, subtract \(l\) and set \(b=d-Bl\). Give the arcs capacities \(u-l\),
attach a source to each \(b_v>0\) with capacity \(b_v\), and attach each
\(b_v<0\) to a sink with capacity \(-b_v\). By integral max-flow/min-cut,
all supply arcs can be saturated exactly when \(b(S)\le (u-l)(\delta^+(S))\)
for every \(S\), the displayed tests on complementary shores.
Here a vector evaluated on a set denotes its sum there.

Multiplying by \(q\) and bringing the net outward value of \(p\) to the
left gives precisely the sum of the \(a_e(S,r)\). A disconnected shore
splits this sum over its components. If a connected shore has disconnected
complement, use each complementary component in turn, orienting the cut
\emph{towards} it. Its complement is connected since all other components
adjoin the original shore. These bonds partition the original cut and preserve
the outward directions. This proves the reduction.
\end{proof}

\step{Maximizing over a bond.}
On singleton bonds both minima are nonpositive since zero is available.
A nonsingleton bond contains no bridge, since it is a minimal edge cut.
Every outward residue assignment on this bond summing to zero modulo \(q\)
extends to a modular circulation. In each shore take a spanning tree, set
other internal edges to zero, and balance successive leaves using their
parent edges. The root balances by the sum condition.

On edge \(e\) the possible minima are exactly the integers from
\(\ell_e(S)\) to \(\ell_e(S)+h\). Their sum must be a multiple of \(q\).
The largest possible sum is therefore \(q\lfloor\score(S)/q\rfloor\).
Indeed, take the upper ends of these windows and subtract the least
nonnegative remainder of \(\score(S)\) modulo \(q\) on any one edge.
This subtracts at most \(h\), and the extension just proved applies.
The maximum is nonpositive exactly when \(\score(S)\le h\). A positive
maximum supplies the obstruction in Lemma~\ref{lem:fixed}. This proves
Theorem~\ref{th:main}.\hfill\(\square\)

\newpage
\heading{3\quad The least uniform capacity}
Write \(b(G)\) for the largest bond size among all components, with
\(b(G)=1\) if there are no edges. Write \(C_q(G)\) for the least nonnegative
integer \(C\) for which the uniform bounds \([-C,C]\) are universal.

\begin{corollary}\label{cor:cap}
For every \(q\ge2\),
\begin{equation}\label{eq:capacity}
 C_q(G)=h-\left\lfloor\frac{h}{b(G)}\right\rfloor,\qquad h=q-1 .
\end{equation}
\end{corollary}
\begin{proof}
A forest has only the zero circulation, and \(b(G)=1\). Otherwise
\(b=b(G)\ge2\), since a spanning tree cut separating the ends of a
non-tree edge is a bond of size at least two. The value \(C=h\) passes
both tests. For \(0\le C\le h\), a bond of size \(j\) has score \(j(h-C)\).
Hence all bond tests pass exactly when \(b(h-C)\le h\).
The least integer solution in this range is \eqref{eq:capacity}. It also
satisfies \(2C\ge h\) since \(b\ge2\), giving the width test.
\end{proof}

For a cycle the answer is \(\lceil h/2\rceil\). In contrast, \(q\)
internally disjoint paths of length two with the same two endpoints give
a simple graph with a bond of size \(q\), forcing \(C=h\). Orient the paths
from the first endpoint to the second. Residue one on every edge then
witnesses failure at \(C=h-1\) for \(q\ge3\).

\step{Recognition with a variable modulus.}
We encode all integers in binary. Nonuniversality has a polynomial
certificate by Theorem~\ref{th:main}. One can check an offending edge or
verify connectivity of both shores and compute the score of a specified
oriented bond. Thus recognition is in coNP.

\begin{corollary}\label{cor:planar}
If \(q\ge3\) is part of the input, recognition with uniform capacity
\(q-2\) is coNP-complete even on planar bipartite graphs of maximum
degree three.
\end{corollary}
\begin{proof}
By \eqref{eq:capacity}, nonuniversality at this capacity is equivalent to
\(b(G)\ge q\). This is precisely the decision problem \textsc{Largest Bond}
with threshold \(q\), which is NP-complete on the stated class
\cite[Theorem~3 of the preprint]{duarte}. Thresholds one and two can be
decided directly by testing for an edge or a cycle, respectively, and
mapped to fixed yes or no instances at threshold three (a \(K_{2,3}\)
or a tree).
\end{proof}

\step{A rounding interpretation.}
Let \(A\) have as columns the signed fundamental cycles of a spanning
forest. Choose signs so the rows on the \(d\) chords form \(I_d\).
Use norm zero for an empty vector. With the convention for linear
discrepancy in \cite{doerr}, put
\[
 D(p)=\min_{z\in\{0,1\}^d}\|A(p-z)\|_\infty\quad(p\in[0,1]^d),
 \qquad \mathcal G_q=\{0,1/q,\ldots,(q-1)/q\}^d.
\]
For \(p=w/q\in\mathcal G_q\), the integral lifts of \(Aw\bmod q\) without
bounds are exactly \(A(w-qz)\) for \(z\in\Z^d\). Indeed, the columns of \(A\)
realize any chord values, and two circulations agreeing on the chords
differ on a forest, hence agree everywhere. This works over both
\(\Z\) and \(\Z/q\Z\), so all modular circulations occur.

Minimizing \(\|A(w-qz)\|_\infty\) over integral \(z\) gives a value at most
\(h\) by Corollary~\ref{cor:cap}. Every minimizer satisfies
\(|w_i-qz_i|\le h\) at each chord. Since \(0\le w_i\le h\), it follows that
\(z_i\in\{0,1\}\). The minimum is thus \(qD(p)\). The function \(D\) is
continuous as a finite minimum, and every point of the cube is within
\(1/q\) in the maximum norm of a grid point. Consequently
\[
 \max_{p\in\mathcal G_q} D(p)=\frac{C_q(G)}q,\qquad
 \max_{p\in[0,1]^d}D(p)=\lim_{q\to\infty}\frac{C_q(G)}q=1-\frac1{b(G)}.
\]

\newpage
\heading{4\quad Polynomial recognition inside the classical bounds}
For a proposed direction of an edge across a cut, its contribution to
\eqref{eq:score} is \(h+L_e\) when the direction agrees with the reference
and \(h-U_e\) otherwise. Both numbers are nonnegative if the interval
lies in \([-h,h]\). This sign condition bounds the number of edges needed
to certify a bad bond.

\begin{theorem}\label{th:poly}
For each fixed \(q\ge2\), universality can be decided in polynomial time
when every interval is contained in \([-h,h]\).
\end{theorem}
\begin{proof}
Check widths on nonbridges. Within one connected component, a bond has
score greater than \(h\) precisely when some subset of at most \(h+1=q\)
of its outward edges has total contribution at least \(q\).
For necessity, add positive contributions until reaching \(q\), using
integrality. Sufficiency follows from nonnegativity on the rest of the bond.

Enumerate every such choice of at most \(q\) distinct edges and proposed
outward directions. For a choice reaching \(q\), let \(X\) be the set
of proposed tails and \(Y\) the set of proposed heads. Reject this choice
if \(X\cap Y\ne\varnothing\). It extends to an oriented bond exactly when
two vertex-disjoint connected subgraphs contain \(X\) and \(Y\),
respectively. The two shores provide such subgraphs in one direction.
Conversely, while vertices remain uncovered, add one adjacent uncovered
vertex to either subgraph it touches. Connectivity of the component
guarantees that some addition is possible. The final two shores stay
connected, and every selected edge crosses in its prescribed direction.

The disjoint connected subgraphs problem is polynomial for bounded
\emph{total} terminal count by Robertson and Seymour \cite{rs}, in the
form recorded by Kern et al.\ \cite[p.~60]{kern}. Here
\(|X|+|Y|\le2q\). Parallel copies can be merged for this connectivity
query alone. The number of choices is polynomial for fixed \(q\).
\end{proof}

\step{One-way and reversible edges.}
There is a simpler test that works even with variable \(q\) in a special
case. Call an edge with interval \([0,h]\) one-way in its reference
direction, and an edge with \([-h,0]\) one-way in the reverse direction.
Call an edge with \([-h,h]\) reversible.

\begin{proposition}\label{prop:mixed}
For these three intervals universality is equivalent to every simple cycle
admitting a traversal consistent with all its one-way edges. The traversal
can be chosen separately for each cycle. Parallel pairs count as cycles.
\end{proposition}
\begin{proof}
Each outward one-way edge contributes \(h\), all other edges zero. Hence the
test is independent of \(q\), and we can take \(q=2\). The binary vector
of a cycle forces a lift to be zero off the cycle and of magnitude one on
it. Conservation forces a consistent traversal. Conversely every binary
circulation is supported on an even subgraph. Split it into edge-disjoint
cycles and sum their consistently directed unit circulations.
\end{proof}

Equivalently, two one-way edges can never point out of the same bond.
This cycle--bond duality is the graphic instance of covariance in an
oriented matroid and contravariance in its dual \cite[p.~489]{kps}.
For recognition, test pairs of one-way edges by the preceding connectivity
query with at most four terminals. The number of queries is independent
of the value of \(q\).

For example, for \(u\to v\) and \(s\to t\), a bad bond exists for this pair
exactly when there are vertex-disjoint paths joining \(u\) to \(s\) and
\(v\) to \(t\). Four distinct terminals give the classical two-paths
problem \cite{shiloach}. Overlap between the two terminal sets rules out
a bad bond for this pair. A repeated vertex within a pair uses a trivial
path and must be avoided by the other path. This includes two parallel
edges pointing in the same direction.

\newpage
\heading{5\quad Hardness one unit beyond the classical bounds}
Widening an interval preserves universality on an individual instance.
It can nevertheless make recognition harder across a class of instances.
In particular, an edge with interval \([-q,q]\) contributes \(-1\)
in either direction. A short list of positive contributions no longer
certifies a violation.

\begin{theorem}\label{th:fixed}
For each fixed \(q\ge2\), deciding universality on simple bipartite
graphs is coNP-complete with intervals restricted to \([0,h]\) and
\([-q,q]\). For each fixed \(q\ge3\), the same holds with the two
symmetric intervals \([-(q-2),q-2]\) and \([-q,q]\).
\end{theorem}
\begin{proof}
Membership was shown in Section~3. We reduce unweighted
\textsc{Max Cut} \cite{gjs} to nonuniversality, adapting the two
extra vertices in the negative-cut reduction of Deng and Papadimitriou
\cite[Lemma~3]{dp}. Let \(H\) be a simple graph with \(n\) vertices and
\(m\) edges and ask whether a cut has at least \(K\) edges, \(1\le K\le m\).
Set \(P=m+1\). Take the vertices of \(H\) and two additional vertices
\(s,t\) as the first part of the output graph. Each path below has length
two and its own new middle vertex in the second part. The two edges of
a path have identical intervals.

\step{Encoding a contribution.}
A negative path uses \([-q,q]\) and contributes \(-1\) if crossed once.
Use one of the following positive constructions throughout, of value \(w\)
when the endpoints are separated and each path is crossed once.
\begin{center}
\begin{tabular}{@{}llcc@{}}
\toprule
Construction between the endpoints & Edge interval & \(w\) & Range\\
\midrule
Two directed paths in opposite directions & \([0,h]\) & \(h\) & \(q\ge2\)\\
One path with arbitrary directions & \([-(q-2),q-2]\) & \(1\) & \(q\ge3\)\\
\bottomrule
\end{tabular}
\end{center}
In the first row one crossing agrees with the path direction and the other
disagrees, giving \(h+0\). In the second the contribution is \(h-(q-2)=1\).
All widths are at least \(h\), including \(2(q-2)\ge h\) in the second row.

\step{Building the graph.}
Place a positive construction on each pair adjacent in \(H\).
Join each vertex of \(H\) to each of \(s,t\) by \(wP\) negative paths.
Between \(s\) and \(t\) place \(N=nP+h/w+1-K\) positive constructions.
This is a positive integer in both cases. The resulting graph is simple,
bipartite and of polynomial size for fixed \(q\).

\step{Checking all bonds.}
If a shore has only middle vertices, it is a singleton by connectivity.
Its score in either orientation is \(-2\), \(h\) or \(2\) for a negative,
directed or symmetric positive path, respectively. The last case occurs
only for \(h\ge2\), so none violates \eqref{eq:score}.

Otherwise each shore contains a first-part vertex. A path with both
ends on the same shore must have its middle vertex there too, or that
vertex would be isolated on the other shore. Each separated path crosses
once. If \(s,t\) are together, at least one original vertex is opposite
them and the score is at most \(wm-2wP<0\).

If \(s,t\) are separated, a partition cutting \(c\) edges of \(H\) has score
\[
  wc-nwP+wN=h+w(c+1-K),
\]
which exceeds \(h\) exactly when \(c\ge K\). Every such partition extends
to a bond. Place each middle vertex with one endpoint. Each original vertex
is joined within its shore to the anchor \(s\) or \(t\) there by a negative
path, and every middle vertex has a neighbour on its shore. This proves
both reductions.
\end{proof}

\newpage
\heading{6\quad Scope and attribution}
\step{Prescribed balances.}
For an integral balance vector \(d\) summing to zero on every component,
the same method tests whether every \(Br\equiv d\pmod q\) has a bounded
lift with \(Bx=d\). Take any integral \(f\) with \(Bf=d\), obtained by
balancing leaves of a spanning forest without bounds. Subtract \(f\)
from both the residues and the intervals. The widths are unchanged and
the new score is \(\score(S)-d(S)\). Thus the right side of
\eqref{eq:score} becomes \(h+d(S)\) in the original coordinates.

\step{Relation to earlier work.}
Tutte's uniform bound and Hoffman's fixed feasibility test are the starting
points. The step that handles all residue assignments at once is the
maximization on a bond in Section~2. The signed cut construction in
Section~5 uses the earlier negative-cut argument \cite{dp}. Its path
replacements implement the required scores with bounded intervals while
retaining connected shores. All results here concern ordinary graphs.

\step{Research and AI assistance.}
Daniel Cahill directed the research. OpenAI's ChatGPT and Codex
provided substantial assistance with developing proofs and extensions,
searching the literature, computational checks and drafting the manuscript.

\begingroup
\small
\renewcommand{\refname}{\large\color{ink}References}

\endgroup

\begin{thebibliography}{10}
\raggedright
\setlength{\itemsep}{4pt}
\bibitem{dp}
X.~Deng and C.~H.~Papadimitriou.
On the complexity of cooperative solution concepts.
\emph{Mathematics of Operations Research} 19 (1994), 257--266.
\doi{10.1287/moor.19.2.257}.

\bibitem{doerr}
B.~Doerr. Linear discrepancy of totally unimodular matrices.
\emph{Combinatorica} 24 (2004), 117--125.
\doi{10.1007/s00493-004-0007-x}.

\bibitem{duarte}
G.~L.~Duarte, H.~Eto, T.~Hanaka, Yasuaki Kobayashi, Yusuke Kobayashi,
D.~Lokshtanov, L.~L.~C.~Pedrosa, R.~C.~S.~Schouery and U.~S.~Souza.
Computing the largest bond and the maximum connected cut of a graph.
\emph{Algorithmica} 83 (2021), 1421--1458.
\doi{10.1007/s00453-020-00789-1}.
\href{https://arxiv.org/abs/2007.04513}{arXiv:2007.04513}.

\bibitem{esperet}
L.~Esperet, K.~Hendrey, A.~Lagoutte, M.~Marseloo, S.~Norin and R.~Steiner.
Nowhere-zero flow reconfiguration. Preprint, 2025, revised 2026,
Theorem~2.3. \href{https://arxiv.org/abs/2512.17342v4}{arXiv:2512.17342v4}.

\bibitem{gjs}
M.~R.~Garey, D.~S.~Johnson and L.~Stockmeyer.
Some simplified NP-complete graph problems.
\emph{Theoretical Computer Science} 1 (1976), 237--267.
\doi{10.1016/0304-3975(76)90059-1}.

\bibitem{hassin}
R.~Hassin. Generalizations of Hoffman's existence theorem for circulations.
\emph{Networks} 11 (1981), 243--254.
\doi{10.1002/net.3230110303}.

\bibitem{kps}
J.~Keijsper, R.~Pendavingh and A.~Schrijver.
Adjacency, inseparability, and base orderability in matroids.
\emph{European Journal of Combinatorics} 21 (2000), 487--502.
\doi{10.1006/eujc.1999.0355}.

\bibitem{kern}
W.~Kern, B.~Martin, D.~Paulusma, S.~Smith and E.~J.~van Leeuwen.
Disjoint paths and connected subgraphs for \(H\)-free graphs.
\emph{Theoretical Computer Science} 898 (2022), 59--68.
\doi{10.1016/j.tcs.2021.10.019}.

\bibitem{rs}
N.~Robertson and P.~D.~Seymour.
Graph minors. XIII. The disjoint paths problem.
\emph{Journal of Combinatorial Theory, Series B} 63 (1995), 65--110.
\doi{10.1006/jctb.1995.1006}.

\bibitem{shiloach}
Y.~Shiloach. A polynomial solution to the undirected two paths problem.
\emph{Journal of the ACM} 27 (1980), 445--456.
\doi{10.1145/322203.322207}.

\bibitem{tutte}
W.~T.~Tutte. A contribution to the theory of chromatic polynomials.
\emph{Canadian Journal of Mathematics} 6 (1954), 80--91.
\doi{10.4153/CJM-1954-010-9}.
\end{thebibliography}
\end{document}